\documentclass[11pt,a4paper]{amsart}
\usepackage[hmargin=25mm,vmargin=24mm,headheight=14pt]{geometry}
\usepackage{amssymb,indentfirst,xcolor}
\usepackage[colorlinks,linkcolor=blue,citecolor=red,urlcolor=blue,linktoc=all,pdfauthor={},pdftitle={Disproof of a domain criterion for restricted enveloping algebras}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\theoremstyle{definition}
\newtheorem*{question}{Question}
\DeclareMathOperator{\ad}{ad}
\begin{document}
\title[Zero divisors in restricted enveloping algebras]{Disproof of a domain criterion for restricted enveloping algebras}
\date{January 2, 2027}
\begin{abstract}
We answer Petrogradsky's 1993 question on zero divisors in restricted enveloping algebras in the negative, even over the field of two elements.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
In 1937 Jacobson \cite[\S4]{J} observed that an associative algebra over a field of characteristic $p>0$ gives rise to a restricted Lie algebra by taking commutators and $p$th powers. Given a restricted Lie algebra $L$ over such a field $k$, when is its restricted enveloping algebra a domain? Here a domain is a nonzero associative algebra with identity and without zero divisors, possibly noncommutative.

Write $F(x)=x^{[p]}$ for the restricted $p$th power on $L$. The restricted enveloping algebra $u(L)$ is the unital associative $k$-algebra generated by the vector space $L$ subject to
\[
 xy-yx=[x,y],\qquad x^p=F(x)\qquad(x,y\in L).
\]
Thus a linear map from $L$ to a unital associative $k$-algebra preserving brackets and $p$th powers extends uniquely to a unital algebra homomorphism from $u(L)$. The injectivity of the canonical map $L\to u(L)$ follows from the restricted Poincar\'e--Birkhoff--Witt theorem \cite[\S2]{SU}.

The restricted subalgebra generated by a subset of $L$ is the smallest Lie subalgebra containing it and closed under $F$. An element $x$ is \emph{$p$-algebraic} if the restricted subalgebra it generates is finite dimensional over $k$. This subalgebra is spanned by
\[
 x,\ F(x),\ F^2(x),\ \ldots,
\]
where $F^i$ denotes iteration and $F^0$ is the identity. Indeed, writing $\ad x$ for $y\mapsto[x,y]$, the restricted power axiom gives $\ad F^i(x)=(\ad x)^{p^i}$. Applying this to $x$ gives $[F^i(x),x]=0$. Hence $(\ad x)^{p^i}$ kills every $F^j(x)$, so the iterates commute. On their span $F$ is additive and satisfies $F(av)=a^pF(v)$ for every vector $v$ in the span and $a\in k$. In a nontrivial relation, solve for the last iterate. The span of the preceding iterates is then stable under $F$. Thus $x$ is $p$-algebraic precisely when the sequence is linearly dependent.

If $u(L)$ is a domain, no nonzero $x\in L$ is $p$-algebraic. Indeed, a relation $\sum_{i=j}^m a_i F^i(x)=0$ with $a_i\in k$, $0\le j\le m$ and $a_j\ne0$ gives
\[
 x^{p^j}\left(a_j\,1+\sum_{i=j+1}^m a_i x^{p^i-p^j}\right)=0.
\]
The first factor is nonzero in a domain. The homomorphism $u(L)\to k$ sending $L$ to zero takes the second factor to $a_j$.

In the fourth edition of the \emph{Dniester Notebook} (1993), V.\,M.~Petrogradsky asked for the converse \cite[Problem 3.59, p.~54]{D}. We use the formulation of Siciliano \cite{S} and Siciliano and Usefi \cite[\S3]{SU}, with the zero element excluded.
\begin{question}
If $L$ has no nonzero $p$-algebraic element, is $u(L)$ a domain?
\end{question}

For abelian $L$ the answer over a perfect field is affirmative. In fact, if $L$ is finitely generated as a restricted Lie algebra, Usefi \cite[Theorem 2.4]{U} decomposes $L$ into a direct sum of cyclic restricted subalgebras. Under the hypothesis of the question, the iterates of a generator of each nonzero summand form a basis of that summand. Sending each chosen generator to a separate indeterminate and its $i$th iterate to the $p^i$th power of that indeterminate gives a map into a polynomial algebra preserving brackets and restricted powers. Its extension to $u(L)$ and evaluation at the generators are inverse since both composites fix the respective algebra generators. For arbitrary abelian $L$ over a perfect field, any two elements of $u(L)$ involve only finitely many elements of $L$. The restricted subalgebra they generate inherits the hypothesis. Its envelope is therefore a domain and embeds in $u(L)$ by extending a basis and applying the restricted Poincar\'e--Birkhoff--Witt theorem.

The role of the field already appears in the work of Passman and Petrogradsky \cite[proof of Lemma 3]{PP} on polycyclic restricted Lie algebras. Over an imperfect field an injective $p$-semilinear map can send a basis to a linearly dependent set. For example, if $t\in k\setminus k^p$, where $k^p=\{a^p:a\in k\}$, the additive map $(a,b)\mapsto a^p+tb^p$ from $k^2$ to $k$ scales by $p$th powers. A nonzero vector in its kernel would give $b\ne0$ and $t=(-a/b)^p$. Yet the images $1,t$ of the standard basis vectors are dependent over $k$.

In 2011 Siciliano \cite{S} compared Petrogradsky's question with the zero divisor problem for group algebras of torsion-free groups. In 2017 Siciliano and Usefi \cite[Proposition 3.6]{SU} proved that for a nonzero abelian restricted Lie algebra $L$, the algebra $u(L)$ is a principal ideal domain precisely when $L$ is infinite dimensional and generated by one element as a restricted Lie algebra. They recorded the general domain question as open immediately before that proposition.

We give two families of counterexamples.
\begin{theorem}\label{two}
Over every finite field $k$ of characteristic two there exists a restricted Lie algebra $L$ of nilpotency class two, generated by four elements under the restricted operations, such that $\dim_k[L,L]=2$, no nonzero element is $2$-algebraic and $u(L)$ has zero divisors.
\end{theorem}

\begin{theorem}\label{imp}
Over every imperfect field $k$ of characteristic $p>0$ there exists an abelian restricted Lie algebra $L$ generated by three elements under the restricted operations such that no nonzero element is $p$-algebraic and $u(L)$ contains an element of nilpotency index $p$.
\end{theorem}

Thus, by Theorem~\ref{imp} and the cyclic decomposition above, the answer is affirmative for every abelian restricted Lie algebra over $k$ if and only if $k$ is perfect.

\section{Zero divisors in characteristic two}
\begin{proof}[Proof of Theorem~\ref{two}]
Let $k$ be a finite field of characteristic two. The additive map $r\mapsto r^2+r$ has kernel $\{0,1\}$, so its image has $|k|/2$ elements. Choose $c\in k$ outside the image. The form $q(a,b)=a^2+ab+cb^2$ on $k^2$ vanishes only at $(0,0)$. Indeed, for $b\ne0$ a zero would give $c=(a/b)^2+a/b$, and for $b=0$ we have $q(a,0)=a^2$. Over $\mathbb F_2$ take $c=1$.

Let $L$ be the vector space over $k$ with basis
\[
 x_1,y_1,x_2,y_2,\qquad z_{i,j}\quad(i=1,2,\ j\ge0).
\]
Define the alternating bilinear bracket by $[x_i,y_i]=z_{i,0}$ for $i=1,2$, with all other brackets of basis vectors zero up to reversal. Every bracket is central, so the Jacobi identity holds. The derived algebra $[L,L]$ has basis $z_{1,0},z_{2,0}$, and $L$ has nilpotency class two. For
\[
 v=\sum_{i=1}^2(a_i x_i+b_i y_i)+\sum_{i,j}d_{i,j}z_{i,j}
\]
with coefficients in $k$ and only finitely many nonzero terms, put
\[
 F(v)=\sum_{i=1}^2 q(a_i,b_i)z_{i,0}+\sum_{i,j}d_{i,j}^2z_{i,j+1}.
\]
We check the three axioms for a restricted square. Homogeneity gives $F(\lambda v)=\lambda^2 F(v)$ for $\lambda\in k$. If $w$ has primed coefficients, then
\[
 F(v+w)-F(v)-F(w)
 =\sum_{i=1}^2(a_i b'_i+a'_i b_i)z_{i,0}=[v,w].
\]
Finally, $\ad F(v)=0=(\ad v)^2$ since $F(v)$ and all brackets are central. The four elements $x_i,y_i$ generate $L$ as a restricted Lie algebra since their brackets give $z_{i,0}$ and $F(z_{i,j})=z_{i,j+1}$.

Give $x_i,y_i$ weight $1$ and $z_{i,j}$ weight $2^{j+1}$. For $v\ne0$ let $d$ be the largest weight occurring with nonzero coefficient. If $d=1$, some pair $(a_i,b_i)$ is nonzero, so the coefficient of $z_{i,0}$ in $F(v)$ is nonzero. If $d=2^{j+1}$, some $d_{i,j}$ is nonzero and the coefficient of $z_{i,j+1}$ in $F(v)$ is $d_{i,j}^2\ne0$. In both cases the largest weight doubles. Thus $F^n(v)$ has largest weight $2^nd$ for every $n\ge0$. In a nontrivial finite relation the term of largest weight could not cancel. Hence $v$ is not $2$-algebraic.

In $u(L)$ put $s=z_{1,0}$, $t=z_{2,0}$, $A=x_1y_1$ and $B=x_2y_2$. The elements $s,t$ are central and $AB=BA$ since the two pairs of generators commute with each other. For $i=1,2$ we have
\[
 x_i^2=z_{i,0},\quad y_i^2=cz_{i,0},\quad y_ix_i=x_iy_i+z_{i,0}.
\]
Consequently
\[
 (x_iy_i)^2=x_i(x_iy_i+z_{i,0})y_i=cz_{i,0}^2+z_{i,0}x_iy_i.
\]
Multiplying the two equations by $t^2$ and $s^2$, respectively, gives the same term $cs^2t^2$ in both. Thus for $N=tA+sB$ we get
\[
 \begin{aligned}
 N^2&=t^2 A^2+s^2 B^2\\
    &=t^2(cs^2+sA)+s^2(ct^2+tB)\\
    &=st(tA+sB)=stN.
 \end{aligned}
\]
It follows that $N(N+st)=0$.

To see that both factors are nonzero, take the following matrices on $k^2$, with identity $I$:
\[
 X=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&c\\1&0\end{pmatrix}.
\]
Direct multiplication gives $X^2=I$, $Y^2=cI$ and
\[
 XY=\begin{pmatrix}1&c\\1&0\end{pmatrix},\qquad
 YX=\begin{pmatrix}0&c\\1&1\end{pmatrix},\qquad XY+YX=I.
\]
On $k^2\otimes_k k^2$ define a linear representation of $L$ by
\[
 \begin{array}{lll}
 x_1\mapsto X\otimes I,&y_1\mapsto Y\otimes I,&z_{1,j}\mapsto I\otimes I,\\
 x_2\mapsto I\otimes X,&y_2\mapsto I\otimes Y,&z_{2,j}\mapsto I\otimes I.
 \end{array}
\]
Operators on different factors commute, and the displayed identities give the required brackets and squares on basis elements. For any two operators $P,Q$ we have $(P+Q)^2=P^2+Q^2+[P,Q]$ in characteristic two. Together with $(\lambda P)^2=\lambda^2 P^2$, this proves compatibility with $F$ on every vector. We obtain a homomorphism $\rho$ from $u(L)$ to the endomorphism algebra of the tensor product.

For the standard column vectors $e_1,e_2$ of $k^2$ we have $XYe_1=e_1+e_2$. Since $\rho(N)=XY\otimes I+I\otimes XY$ and $\rho(st)=I\otimes I$, we find
\[
 \begin{aligned}
 \rho(N)(e_1\otimes e_1)&=e_2\otimes e_1+e_1\otimes e_2,\\
 \rho(N+st)(e_1\otimes e_1)&=e_2\otimes e_1+e_1\otimes e_2+e_1\otimes e_1.
 \end{aligned}
\]
Both vectors have $e_2\otimes e_1$-coefficient $1$, so both factors are nonzero.
\end{proof}

\section{An abelian example over an imperfect field}
\begin{proof}[Proof of Theorem~\ref{imp}]
Choose $t\in k\setminus k^p$ and a root $\alpha$ of $T^p-t$ in an algebraic closure of $k$. Then $\alpha\notin k$. In the polynomial algebra $k(\alpha)[s]$ in one indeterminate $s$, take the restricted Lie algebra over $k$ with zero bracket and $F(f)=f^p$. Indeed, for an abelian Lie algebra the restricted power axioms reduce to additivity and $F(af)=a^pF(f)$ for $a\in k$, both of which hold here.

Let $L$ be the restricted $k$-subalgebra generated by $s,\alpha s,\alpha s^p$. A $k$-basis of $L$ is
\[
 s^{p^j}\quad(j\ge0),\qquad \alpha s,\qquad \alpha s^p.
\]
All these elements belong to $L$, and their span is closed under $F$ since
\[
 F(s^{p^j})=s^{p^{j+1}},\qquad F(\alpha s)=ts^p,\qquad F(\alpha s^p)=ts^{p^2}.
\]
In a linear relation, comparing coefficients at degrees $1$ and $p$ gives two relations between $1$ and $\alpha$, which are independent over $k$. The remaining powers of $s$ have pairwise distinct degrees greater than $p$. This proves the basis assertion.

All basis elements have zero constant term, so every nonzero $f\in L$ has positive degree $d$. The leading coefficient of $F^n(f)$ is the $p^n$th power of that of $f$, so $\deg F^n(f)=p^nd$. The distinct degrees imply linear independence over $k$ of all the iterates, including $f$.

Write $X,Y,Z$ for the images of $s,\alpha s,\alpha s^p$ in $u(L)$. They commute, and the restricted power relations give $Y^p=tX^p$ and $Z^p=tX^{p^2}$. Thus $N=YX^{p-1}-Z$ satisfies
\[
 N^p=Y^p X^{p(p-1)}-Z^p=tX^{p^2}-tX^{p^2}=0.
\]
The inclusion of $L$ in $k(\alpha)[s]$ induces a homomorphism that kills $N$, since $(\alpha s)s^{p-1}=\alpha s^p$. To determine the nilpotency index of $N$, let $\varepsilon$ denote the class of $T$ in $k[T]/(T^p)$. Define a $k$-linear map from $L$ to this quotient by
\[
 s^{p^j}\mapsto0\quad(j\ge0),\qquad \alpha s\mapsto0,\qquad
 \alpha s^p\mapsto\varepsilon.
\]
It preserves brackets by commutativity. The formulas for $F$ show that it kills $F(L)$, and every scalar multiple of $\varepsilon$ has zero $p$th power. Hence it extends to an algebra homomorphism on $u(L)$. The image of $N^{p-1}$ is $(-\varepsilon)^{p-1}\ne0$ since $T^{p-1}$ is not divisible by $T^p$. Thus $N$ has index $p$, and $N$ and $N^{p-1}$ are nonzero factors with zero product.
\end{proof}

\bigskip
{\footnotesize
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address}: \href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}\par}

\begin{thebibliography}{9}
\bibitem{D} V.~T. Filippov, V.~K. Kharchenko and I.~P. Shestakov (eds.),
\href{https://old.math.nsc.ru/LBRT/a1/files/dnestr93.pdf}{\emph{Dnestrovskaya tetrad'}} (Dniester Notebook), 4th ed., Novosibirsk, 1993 (Russian).
\bibitem{J} N. Jacobson, \href{https://doi.org/10.1090/S0002-9947-1937-1501922-7}{Abstract derivation and Lie algebras}, Trans. Amer. Math. Soc. \textbf{42} (1937), 206--224.
\bibitem{PP} D.~S. Passman and V.~M. Petrogradsky, \href{https://people.math.wisc.edu/~passman/polylie.pdf}{Polycyclic restricted Lie algebras}, Comm. Algebra \textbf{29} (2001), 3829--3838.
\bibitem{S} S. Siciliano, Answer to \href{https://mathoverflow.net/questions/64463/when-is-a-restricted-enveloping-algebra-a-domain-a-finitely-generated-domain}{When is a restricted enveloping algebra a domain? A finitely generated domain?}, MathOverflow, June 26, 2011.
\bibitem{SU} S. Siciliano and H. Usefi, \href{https://doi.org/10.1016/j.jpaa.2017.01.003}{Enveloping algebras that are principal ideal rings}, J. Pure Appl. Algebra \textbf{221} (2017), 2573--2581.
\bibitem{U} H. Usefi, \href{https://doi.org/10.2140/pjm.2010.246.487}{Isomorphism invariants of restricted enveloping algebras}, Pacific J. Math. \textbf{246} (2010), 487--494.
\end{thebibliography}
\end{document}